\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=26mm,right=26mm,top=23.5mm,bottom=24.5mm,headheight=15pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,enumitem,xcolor,fancyhdr}
\usepackage[hypertexnames=false,bookmarksnumbered=true]{hyperref}
\definecolor{accent}{HTML}{135D64}
\hypersetup{colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
 pdfauthor={Yangcheng Li},
 pdftitle={Topological Rigidity and Integral Homology of Compatibility Obstructions},
 pdfsubject={Connectivity of activity complexes and the homology of coset complements},
 pdfkeywords={Malcev algebra, normal supplement, nerve, noncover complex, nilpotent group, binary matroid}}
\newcommand{\runningtitle}{Topology of Compatibility Obstructions}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{plain}
\newtheorem*{mainA}{Theorem A}
\newtheorem*{mainB}{Theorem B}
\numberwithin{equation}{section}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,topsep=4pt,itemsep=3pt,parsep=0pt}
\newtheorem*{mainC}{Theorem C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\M}{\mathcal M}
\newcommand{\HH}{\widetilde H}
\newcommand{\End}{\operatorname{End}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv~#1}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\Spec}{\mathcal R}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\sqtop}{\put(0,10){\line(1,0){10}}}
\newcommand{\sqbot}{\put(0,0){\line(1,0){10}}}
\newcommand{\sqleft}{\put(0,0){\line(0,1){10}}}
\newcommand{\sqright}{\put(10,0){\line(0,1){10}}}
\newcommand{\markedsq}[1]{\begingroup\setlength{\unitlength}{1.15pt}%
  \raisebox{-3.3pt}{\begin{picture}(14,14)(-2,-2)
  \color{black!32}\linethickness{0.35pt}\sqtop\sqbot\sqleft\sqright
  \color{accent}\linethickness{1.55pt}#1
  \color{black}\put(0,0){\circle*{2.2}}\put(10,0){\circle*{2.2}}
  \put(0,10){\circle*{2.2}}\put(10,10){\circle*{2.2}}
  \end{picture}}\endgroup}
\begin{document}
\title{Topological Rigidity and Integral Homology\\of Compatibility Obstructions}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $B<G$ be a proper subgroup of a finite group. For each
normal subgroup $Z$ in a given family, take the simplex on
the minimal normal supplements of $B$ that are not contained in
$Z$. Let $r\ge3$ be the least number of these simplices needed
to cover all minimal normal supplements. We prove that their
union is $(r-2)$-connected or has the homotopy type of a single
$(r-2)$-sphere. The latter case requires even $r$ and exactly
$r$ facets. This alternative extends to finite Mal'cev algebras.
For groups, failure of $(r-1)$-connectivity requires an elementary
abelian $2$-section of rank at least $r-1$ in $B$. When $B$ is
nilpotent, the integral homology in degree $r-1$ is free and we
determine all its possible ranks. Each positive rank $b$ forces
a wedge of $b$ spheres of dimension $r-1$. A filtration of nerves
of coset complements reduces the classification to binary affine
flats of codimension at most two.
\end{abstract}


\section{From a covering number to a homotopy type}\label{sec:start}

Two nested subgroups of a direct product can have the same
projections on every $k$ coordinates. The action of the larger
group on the cosets of the smaller one records the ambiguity
left by these projections. When the larger group is the full
set of tuples passing the projection tests, a covering number
determines which $k$ are possible for a prescribed action
\cite{LiGroup}. What does the same number tell us about the
intersections of the sets in the cover?

Let $B<G$ be a proper subgroup of a finite group. Write $\M$ for the
inclusion-minimal members of $\{N\trianglelefteq G:NB=G\}$.
These are the minimal normal supplements of $B$. Equivalently
they are minimal among the normal subgroups acting transitively
on $G/B$. Minimality here always refers to inclusion.
For normal subgroups $Z_i$ indexed by a finite set $I$ put
\begin{equation}\label{eq:objects}
 F_i=\{N\in\M:N\nleq Z_i\},\qquad
 \Delta=\bigcup_{i\in I}2^{F_i},\qquad
 D=\{S\subseteq I:\bigcap_{i\in S}F_i\ne\varnothing\}.
\end{equation}
Here $2^F$ is the simplex on $F$. We call $N$ \emph{active} at $i$
when $N\in F_i$, and call $\Delta$ the activity complex.
Its facets are the distinct maximal $F_i$. The labelled nerve $D$
can have more vertices than there are facets. The two complexes
are homotopy equivalent by Dowker's theorem
\cite[Theorem~4.4]{Barmak}. We suppress realization signs and
use integral homology throughout.

Put $Z_S=\bigcap_{i\in S}Z_i$, with $Z_\varnothing=G$. We study
the finite covering number
\begin{equation}\label{eq:capacity}
 r=\min\{|S|:\bigcup_{i\in S}F_i=\M\}
  =\min\{|S|:Z_SB\ne G\},\qquad 3\le r<\infty.
\end{equation}
The equality follows because every normal supplement contains
a minimal one. We call $S$ \emph{feasible} if $Z_SB=G$. Thus
the witness conditions are
\[
\begin{array}{rcl}
 S\text{ feasible}&\Longleftrightarrow&
    \exists\,N\in\M\ \ \forall i\in S,\quad N\le Z_i,\\
 S\in D&\Longleftrightarrow&
    \exists\,N\in\M\ \ \forall i\in S,\quad N\nleq Z_i.
\end{array}
\]
They may hold with different witnesses. A label with $F_i=\varnothing$
belongs to no face of $D$ and can be deleted without changing
$\Delta$, $D$ or $r$. We delete all such labels.

\begin{example}[A parity check]\label{ex:parity}
Take $G=\F_2^r$, $B=\ker(\sum_i x_i)$ and $Z_i=\ker x_i$.
A minimal supplement is a line with a unique nonzero vector of
odd weight. For a proper subset $S$, a unit vector outside
$S$ witnesses feasibility. An odd support containing $S$
witnesses $S\in D$, adding one outside index if $|S|$ is even. The full set is infeasible, and is a face
exactly for odd $r$. For $r=4$ the nerve is the boundary of a
tetrahedron. For $r=3$ it is a filled triangle.
\end{example}

\subsection{Main results}

We use the same definitions in a finite algebra $A$ with a Mal'cev
term $p$, so $p(x,y,y)=p(y,y,x)=x$. Given a nonempty proper
subalgebra $L$, write $E[L]$ for the union of congruence classes
of $E$ meeting $L$. A congruence is \emph{saturating} if $E[L]=A$.
Let $\M=\M_A(L)$ be the set of minimal saturating congruences.
Take congruences $Z_i$, put $Z_S=\bigwedge_{i\in S}Z_i$, and
use $Z_S[L]=A$ as the feasibility condition. Groups have $p(x,y,z)=xy^{-1}z$.

\begin{mainA}[The sphere alternative]
For $3\le r<\infty$ exactly one of the following holds.
\begin{enumerate}
\item $\Delta$ is $(r-2)$-connected.
\item $r$ is even and $\Delta$ has exactly $r$ facets whose nerve
is the simplex boundary on $r$ vertices. Then $\Delta\simeq S^{r-2}$,
and the oriented boundary of \emph{every} minimum cover generates
$\HH_{r-2}(D)\cong\Z$.
\end{enumerate}
In particular $\Delta$ is always $(2\lceil r/2\rceil-3)$-connected.
\end{mainA}

\begin{mainB}[A necessary section of the stabilizer]
For $3\le r<\infty$ and arbitrary $B<G$ in a finite group, if $\Delta$ is not
$(r-1)$-connected, there exist normal subgroups $K\le H$ of $B$
such that $H/K$ is elementary abelian of order at least $2^{r-1}$
and of exponent two. In particular, an odd-order stabilizer or
one with cyclic Sylow $2$-subgroups forces $(r-1)$-connectivity.
\end{mainB}

\begin{mainC}[Integral homology for nilpotent stabilizers]
If $3\le r<\infty$ and $B$ is nilpotent, then $\HH_{r-1}(\Delta)$ is free abelian.
As $G$, $B$ and the family vary at fixed $r$, the possible
ranks form the set
\begin{equation}\label{eq:list}
 \Spec_r=
 \begin{cases}
 \{0,4\}\cup\{2^{s-1}-\ind_{s=r}:1\le s\le r\},
                    &r\ \text{odd},\\
 \{6\}\cup\{2^s-1-\ind_{s=r}:0\le s\le r\},
                    &r\ \text{even}.
 \end{cases}
\end{equation}
Here $\ind_{s=r}$ equals one if $s=r$ and zero otherwise.
If the rank is $b>0$, then $\Delta\simeq\bigvee^b S^{r-1}$.
All ranks occur for faithful transitive actions of supersolvable
groups with elementary abelian $2$-stabilizers, even using only
centralizers of chief factors.
\end{mainC}

For example, $\Spec_3=\{0,1,2,3,4\}$ and
$\Spec_4=\{0,1,3,6,7,14\}$. At $r=4$ a single $2$-sphere can occur,
as can a wedge of fourteen $3$-spheres, but a wedge of two
$3$-spheres cannot occur under the hypotheses of Theorem~C.
The word \emph{nilpotent} in Theorem~C applies to $B$ alone.
Theorem~B gives a necessary condition in the general case,
without asserting that such a section forces nonzero homology.
Indeed, in Example~\ref{ex:parity} for odd $r$, $B$ itself
has the specified rank while $D$ is a simplex.

Positive rank at every odd $r$ and Example~\ref{ex:parity} at
even $r$ show that Theorem~A is sharp. For rank zero the distinction is subtler.
Example~\ref{ex:zero} gives a sphere in degree $r$ even when
the groups in both degrees $r-2$ and $r-1$ vanish.

\subsection{Relation to previous work}

The uniform projection criterion in \cite{LiAlg} uses families
whose higher commutators persist under repetition. For finite
group actions, chain centralizers compute the possible test sizes
\cite[Theorem~A]{LiGroup}. Section~\ref{sec:persist} describes how
these two constructions enter \eqref{eq:objects}. Our arguments
start with arbitrary congruences or normal subgroups and require
no realization theorem.

As a hypergraph complex, $\Delta$ consists of the noncovers of
the hypergraph on $\M$ with edges $\M\setminus F_i$.
Kim and Kim \cite{Kim} bound the Leray number of noncover
complexes by domination parameters. The number $r$ here counts
sets $F_i$ needed to exhaust $\M$. An arbitrary cover gives no
such connectivity bound, as a partition into $r$ sets shows.
The additional input is an exchange property of minimal
supplements. It gives a contraction on a skeleton and a
retraction criterion for the sphere case
(Sections~\ref{sec:exchange} and~\ref{sec:sphere}).
Section~\ref{sec:binary} compares different contractions to
obtain Theorem~B.

For nilpotent $B$ the inactive sets lift to cosets.
Classical coset posets order proper cosets by inclusion
\cite{Ramras}, while results on irredundant coset covers
relate the number of cosets to the index of their common
direction \cite{Nagy}. We study the nerve of their
\emph{complements}. Sections~\ref{sec:cosets}--\ref{sec:reduce}
filter this nerve by a submodular rank defect. The initial
matroid is classical \cite{Oxley}. We show which independent
sets extend a given face and identify the dimensions of all
subsequent attachments. This reduces nonvanishing in degree
$r-1$ to a binary affine problem. For hyperplanes the resulting
binary nerve is a matroid Steiner complex, whose homotopy type is
classical \cite{Ports,Chari,Swartz}. Section~\ref{sec:ranks} determines
the possible ranks at fixed $r$, including the effect of
codimension-two flats.

\section{Exchanging minimal saturating congruences}\label{sec:exchange}

The task is to activate a new label while controlling all labels
already active. Congruences in a Mal'cev algebra permute, so their
join is their relational composite and the congruence lattice is
modular. Indeed, for $x\,E\,y\,F\,z$, the element $p(x,y,z)$
reverses the two steps. The modular identity for $U\le W$ follows
by factoring a pair in $(U\vee V)\wedge W$ through a $U$-step
and a $V$-step, the latter necessarily in $W$.
Write $J_E$ for the congruence of $A$ generated by $E\cap L^2$.

\begin{lemma}[Lifting a restricted congruence]\label{higher:lift}
Suppose $T$ is saturating. For any congruence $E$, if $x\in A$ and $c\in L$ satisfy $x\,(T\vee J_E)\,c$, then some $l\in L$ satisfies $x\,T\,l\,E\,c$. Also
\[
                   \big((E\wedge T)\vee J_E\big)[L]=(E\wedge T)[L].
\]
\end{lemma}
\begin{proof}
The map $L\to A/T$ is a surjective homomorphism. The image of $E\cap L^2$ on $A/T$ is a compatible
reflexive relation. Such a relation is a congruence, since applying
$p$ coordinatewise to $(b,b),(a,b),(a,a)$ gives symmetry and
applying it to $(a,b),(b,b),(b,c)$ gives transitivity. Its pullback
contains $T$ and $E\cap L^2$ and is contained in $T\vee J_E$.
The image is therefore $(T\vee J_E)/T$. For $x\,(T\vee J_E)\,c$ with $x\in A$ and $c\in L$,
choose $u,v\in L$ with $x\,T\,u\,E\,v\,T\,c$. Then $l=p(u,v,c)$ belongs to $L$ and
$x\,T\,l\,E\,c$ by the Mal'cev identities. This proves the first assertion. If $x\,((E\wedge
T)\vee J_E)\,c$, we also have $x\,E\,c$, so $x\,(T\wedge E)\,l$. This gives the asserted
equality of saturations, as the reverse inclusion is immediate.
\end{proof}

\begin{theorem}[Exchange for congruence supplements]\label{higher:malexchange}
Let $X,Y,Z$ be congruences with all three pairwise meets saturating and $R=X\wedge Y\wedge Z$
not saturating. For $N\in\mathcal M_A(L)$ with $N\le Z$, there is $N'\in\mathcal M_A(L)$
satisfying
\[
                   N'\nleq Z,\qquad N'\vee X=N\vee X .
\]
If $N\le Y\wedge Z$, the same $N'$ can also be required to satisfy $N'\nleq Y$.
\end{theorem}
\begin{proof}
Set $U=X\wedge Y$, $V=X\wedge Z$, $W=Y\wedge Z$, $S=U\vee V$, $J=J_S$, and $\alpha=R\vee
J_Z$. Applying Lemma~\ref{higher:lift} with $(E,T)=(Z,U)$ and $(S,W)$ gives
\[
                   \alpha[L]=R[L], \qquad J[L]\subseteq R[L],
\]
because $Z\wedge U=S\wedge W=R$. Indeed $R\le S\le X$ and $W=Y\wedge Z$. Also $Z=\alpha\vee V$. Indeed,
lift the two ends of any $Z$-pair to $L$ using $V$. The two lifted elements are $Z$-related
as $V\le Z$, and hence $\alpha$-related.

Consider the congruence
\[
                   P=(\alpha\vee U)\wedge (N\vee J).
\]
For any $x\in A$, choose $b\in L$ with $x\,N\,b$. Since $N\le Z=\alpha\vee V$, choose $v$
with $x\,\alpha\,v\,V\,b$, and then $w\in L$ with $v\,U\,w$. Now $b\,S\,w$, so $b\,J\,w$ and
$x\,P\,w$. Thus $P$ is saturating. Pick $N'\in\mathcal M_A(L)$ below $P$. By modularity
$(\alpha\vee U)\wedge Z=\alpha$ since $U\wedge Z=R\le\alpha\le Z$. This gives $N'\nleq Z$.

To check the preserved image, take any $x\in A$ and choose $b,c\in L$ with $x\,N\,b$ and
$x\,N'\,c$. Since $N'\le N\vee J$, we have $b\,(N\vee J)\,c$. Lemma~\ref{higher:lift} with
$T=N$, $E=S$ gives $l\in L$ with $b\,N\,l\,S\,c$. In particular $l\,J\,c$, so $x\,N\,l$ and $x\,(N^\prime\vee J)\,l$. Hence
$N\wedge(N'\vee J)$ is saturating. Minimality gives $N\le N'\vee J$, so $N\vee J=N'\vee J$.
As $J\le X$, the desired identity follows.

Finally suppose $N\le Y\wedge Z$. For $x\,(P\wedge Y)\,b$ with $b\in L$, write
$x\,N\,z\,J\,b$. Then $z\in R[L]$ and $z\,Y\,b$ since $N\le Y$. Hence $z\,(S\wedge Y)\,b$.
By modularity $S\wedge Y=U\vee(V\wedge Y)=U$.
Thus $z\,U\,b$ and $x\,(\alpha\vee U)\,b$, while $x\,Z\,z$.
We obtain $x\,((\alpha\vee U)\wedge Z)\,z$, that is, $x\,\alpha\,z$.
This puts $x$ in $\alpha[R[L]]=R[L]$. Thus $P\wedge Y$ is not saturating, giving the second
noncontainment as well.
\end{proof}

\begin{lemma}[Supports on an irredundant cover]\label{lem:odd}
For any inclusion-minimal infeasible set $C$, every odd subset
of $C$ occurs as the exact support $\{i\in C:N\in F_i\}$ of
some $N\in\M$. If $C\notin D$, then $|C|$ is even and these
are all the possible supports.
\end{lemma}
\begin{proof}
The feasibility of $C\setminus\{i\}$ gives support $\{i\}$.
To add two absent indices $j,k$, apply
Theorem~\ref{higher:malexchange} with
\[
 X=Z_{C\setminus\{j,k\}},\qquad Y=Z_j,\qquad Z=Z_k .
\]
All pairwise meets saturate by minimality, since $|C|\ge3$.
Equality of the joins with $X$ preserves containment in every
other $Z_i$ for $i\in C$. Iteration gives all odd subsets.
If $C\notin D$, an even support could be enlarged in pairs
to the entire even set $C$, a contradiction.
\end{proof}

Say that a label $b$ is \emph{available} at a feasible set $U$
if some feasible $W\supseteq U$ becomes infeasible on adjoining
$b$. Availability can only decrease as $U$ grows. We write
$U+b$ for $U\cup\{b\}$.

\begin{lemma}[Extending a face]\label{higher:extend}
If $U\in D$, $U+b$ is feasible and $b$ is available at $U$,
then $U+b\in D$.
\end{lemma}
\begin{proof}
Take a minimal witness $W$ above $U$ and $a\in W\setminus U$.
The congruences $X=Z_{W\setminus\{a\}}$, $Y=Z_a$, $Z=Z_b$
have saturating pairwise meets by feasibility of $W$, minimality
of $W$ and $r>2$, respectively. The triple meet fails to
saturate. If a witness for $U\in D$ lies below $Z$, exchange it
by Theorem~\ref{higher:malexchange}. All labels in $U$ are
preserved because their congruences contain $X$.
\end{proof}

\section{The first possible homology group}\label{sec:sphere}

Call an infeasible set of cardinality $r$ a \emph{minimum cover}.
Lemma~\ref{lem:odd} puts every proper subset of such a cover in
$D$. We first fill the missing simplices, then determine which
fillings can be retracted. Write $\partial 2^C$ for the
simplex boundary, $K*L$ for the simplicial join on disjoint
vertex sets and $K^{(j)}$ for the $j$-skeleton. Two maps of
simplicial complexes are contiguous if the union of their images
of each simplex is a face. Their realizations are then homotopic
by linear interpolation.

\begin{proposition}\label{prop:fill}
The complex $D^+=D\cup\bigcup_{C\text{ minimum cover}}2^C$
is $(r-2)$-connected. The boundaries of the missing minimum
covers generate $\HH_{r-2}(D)$.
\end{proposition}
\begin{proof}
The $(r-2)$-skeleta of $D^+$ and $D$ coincide. Call this skeleton $D_0$. Fix an ordered
minimum cover $(b_1,\ldots,b_r)$. For each nonempty face $S$ of $D_0$, define
\[
 i(S)=\min\{i:\ \text{some feasible }W\supseteq S
                         \text{ has } W\cup\{b_i\}\text{ infeasible}\}.
\]
Such a label exists by adjoining the fixed cover to the feasible set $S$ one member at a time
until feasibility fails. Here $W$ may use any labels in $I$. This makes $i(S)$ nondecreasing
under inclusion. For $k<i(S)$, adjoining $b_k$ to \emph{any} feasible superset of $S$
preserves feasibility.

For each flag $S_0\subsetneq\cdots\subsetneq S_t$ of nonempty faces of $D_0$, we claim that for every $0\le j\le t$,
\[
               S_j\cup\{b_{i(S_j)},\ldots,b_{i(S_t)}\}\in D^+ .
\]
Start with $S_j$ and adjoin the selected labels in order, skipping repetitions. At step $m\ge
j$, let $U$ be the current set and $b=b_{i(S_m)}$ a new selected label. The witness $W$ in
the definition of $i(S_m)$ contains $S_j$. Enlarge $W$ by the earlier selected labels from
this process. Each of their indices is smaller than $i(S_m)$, so the enlarged set is still
feasible, contains $U$, and becomes infeasible on adjoining $b$. Also
\[
             |U\cup\{b\}|\le |S_j|+m-j+1\le |S_m|+1\le r.
\]
At every step before the last the bound is strictly less than $r$, so by induction $U\in D$.
If $U\cup\{b\}$ is feasible, Lemma~\ref{higher:extend} puts it in $D$. Otherwise this is the
last step and $U\cup\{b\}$ is a minimum cover, whose simplex was included in $D^+$. This
proves the claim.

Now the map $S\mapsto b_{i(S)}$ on the vertices of the barycentric subdivision of $D_0$ is
simplicial into $D^+$, with image in the simplex on the fixed cover. It is homotopic in $D^+$
to the inclusion. Indeed, choose any $a(S)\in S$ to approximate the inclusion. On each
subdivided prism over a flag, take initial vertices through position $j$ to $a(S_m)$ and
terminal vertices from $j$ onward to $b_{i(S_m)}$. The initial images lie in $S_j$, so the
claim verifies every simplex of the prism. The resulting map into the fixed simplex
contracts. Thus the inclusion of the $(r-2)$-skeleton of $D^+$ is nullhomotopic, proving
$(r-2)$-connectivity by cellular approximation.

Only cells of dimension $r-1$ were added. In particular
$D$ is $(r-3)$-connected by relative cellular approximation.
Since $\HH_{r-2}(D^+)=0$, the connecting
homomorphism $H_{r-1}(D^+,D)\to\HH_{r-2}(D)$ is therefore
onto and sends each relative cell to its oriented boundary.
\end{proof}

\begin{lemma}[An outside label]\label{lem:cone}
Suppose $C$ is a minimum cover with $C\notin D$ and $z\notin C$.
Then $F_z\subseteq F_i$ for some $i\in C$, or
$2^{\{z\}}*\partial 2^C\subseteq D$.
\end{lemma}
\begin{proof}
Put $Y_i=Z_{C\setminus\{i\}}$ and
$E=\{i\in C:Z_z\wedge Y_i\text{ is not saturating}\}$.
If $i,j\in E$ are distinct, the $r-1$ labels
$\{z\}\cup(C\setminus\{i,j\})$ are feasible. A minimal supplement inactive
there would have support exactly $\{i,j\}$ on $C$, contrary to
Lemma~\ref{lem:odd}. Hence $|E|\le1$.

If $E=\varnothing$, start at $\{z\}$ and add the members of
$C\setminus\{i\}$ one by one. Each step is feasible. When adding
$j$, the set $\{z\}\cup(C\setminus\{j\})$ witnesses availability,
so Lemma~\ref{higher:extend} applies. Doing this for every $i$
gives the cone.

Let $E=\{i\}$ and $F_z\nsubseteq F_i$. A member of
$F_z\setminus F_i$ has odd support inside $C\setminus\{i\}$.
Add the remaining labels of this facet in pairs. For each pair
$j,k$ use
\[
 X=Z_z\wedge Z_{C\setminus\{j,k\}},\qquad Y=Z_j,\quad Z=Z_k .
\]
The first two pairwise meets saturate since $j,k\notin E$,
and the third does since $r>2$. The triple fails. Thus the
exchange preserves activity at $z$. For the facet omitting
$l\ne i$, start with a minimal supplement below $Y_i$. It is active at $z$
because $i\in E$, and has support $\{i\}$ on $C$. Add the other
$r-2$ labels of the facet in pairs as above.
\end{proof}

\begin{proof}[Proof of Theorem A]
If each missing minimum cover has a cone as in
Lemma~\ref{lem:cone}, extend the identity of $D$ over every
added simplex by sending its barycentre to the cone vertex and
extending linearly on the cones over its boundary faces.
This defines a retraction $D^+\to D$, since distinct added
simplices meet in $D$. Proposition~\ref{prop:fill} gives the
first alternative.

Otherwise a missing cover $C$ has no such cone. All $F_z$ lie
inside the $F_i$ for $i\in C$, which are incomparable by
minimality. These are exactly the facets. Their nerve is
$\partial 2^C$, and $r$ is even by Lemma~\ref{lem:odd}.
More precisely, map each label $z$ to a dominating $i\in C$,
fixing $C$. This defines a simplicial retraction of $D$ onto
$\partial 2^C$. Its composite with inclusion is contiguous to
the identity, since any common witness still works after
adjoining the images. Every other minimum cover maps onto $C$,
as its images must still cover $\M$. The map on its $r$ labels
is therefore bijective, so its boundary represents a generator
up to sign. Dowker duality transfers the homotopy conclusions
to $\Delta$.
\end{proof}

\section{Complexes from projection tests}\label{sec:persist}

Here are two ways in which the sets in \eqref{eq:objects} arise
without choosing arbitrary $Z_i$. Both give the same distinction
between a covering number and the topology of the cover.

\subsection{Persistent commutators}

For a finite Mal'cev algebra use the higher commutator, with
$[\beta]=\beta$. A subset $F$ of $\M$ is \emph{persistent}
if every nonempty list from $F$, allowing repetitions, has
nonzero commutator. This is the nonvanishing condition for the
extended commutator of \cite[Eq.~(9.1)]{AMseq} with no fixed entries.
Indeed there are only finitely many commutator values, and
for $F\ne\varnothing$ concatenating one list for each value
realizes their meet by deletion. For $F=\varnothing$ take the
empty meet to be $1_A$. Write $\mathcal P$ for the complex of
persistent subsets. Its covering number appears in the uniform
test criterion of \cite{LiAlg}.

\begin{proposition}\label{prop:persist}
If the facets of $\mathcal P$ cover $\M$, then $\mathcal P$
is an activity complex with the same covering number. In
particular Theorem~A applies when this number is at least three.
\end{proposition}
\begin{proof}
We use symmetry, monotonicity, deletion and distribution over
nonempty joins \cite[Section~5, (HC2)--(HC4), (HC7)]{Opr}.
For each nonpersistent family choose one list with zero
commutator. By finiteness there is $b\ge1$ bounding all
multiplicities in these lists. Any list containing at least
$b$ copies of each member of a nonpersistent family has zero
commutator, by deletion.

For a facet $F$ put $Z_F=\bigvee_{\gamma\in\M\setminus F}\gamma$.
If the join is empty it is zero, which dominates no member
of $\M$. Otherwise let $m=|\M\setminus F|$. If $\beta\in F$
were below $Z_F$, take $b$ copies of each member of $F$ and
$bm$ additional copies of $\beta$. The commutator is nonzero.
Replacing the additional entries by $Z_F$ can only increase it.
After expanding these joins each term has at least $b$ copies
of some $\gamma\notin F$, so vanishes by nonpersistence of
$F\cup\{\gamma\}$. This contradiction proves
$F=\{N\in\M:N\nleq Z_F\}$.
\end{proof}

\subsection{Centralizers and faithful realizations}

In a group a chief factor $U/V$ is a nontrivial section between
normal subgroups of $G$ with no intermediate normal subgroup.
Using all $Z_i=C_G(U/V)$ gives the \emph{chief} complex. For
a second choice take the poset of nonidentity normal subgroups
$J$ having a unique largest proper $G$-normal subgroup $J^-$
inside $J$. Each maximal chain $c$ in this poset gives one label
\[
 Z_c=\bigcap_{J\in c}C_G(J/J^-).
\]
Use $r_{\rm ch}$ for the covering number of the sets $F_c$
and set $r_{\rm ch}=\infty$ if these sets do not cover $\M$.
The chain construction enters projection compatibility in the
following precise form \cite[Theorem~A]{LiGroup}. Fix a faithful
transitive action on $G/B$. For $2\le k<m$ and a subgroup
$H\le\prod_{j=1}^m G_j$ of a product of finite groups put
\[
 P_k(H)=\bigcap_{|U|=k}\operatorname{pr}_U^{-1}
                         \big(\operatorname{pr}_U H\big).
\]
As $m>k$ and the factors vary, the faithful image of the
action of $P_k(H)$ on $P_k(H)/H$ is permutation isomorphic
to the prescribed action for some $H$ exactly when $k<r_{\rm ch}$.
The threshold in this criterion uses the chains. Our topological
results apply to the chief and the chain families separately,
each with its own finite covering number at least three.

\begin{proposition}[Simultaneous realization]\label{prop:sign}
Let $T$ be a finite binary vector space, $0\ne\lambda\in T^*$,
and let distinct nonzero $\chi_1,\ldots,\chi_m$ span $T^*$.
On $X=\{x\in T:\lambda(x)=1\}$ consider the sets
$F_i=\{x:\chi_i(x)=1\}$. Their complex is realized by both
the chief and the chain construction for a single faithful
transitive action with elementary abelian $2$-stabilizer.
\end{proposition}
\begin{proof}
Let $V=\F_3^m$ and $G=V\rtimes T$, with $t$ acting on the
$i$th line by $(-1)^{\chi_i(t)}$. Set $B=\ker\lambda\le T$.
A normal subgroup inside $B$ centralizes $V$, since its
commutator with $V$ lies in their trivial intersection. The
characters span $T^*$, so this subgroup is trivial. Thus the coset action is faithful. An invariant flag
of coordinate sums followed by a flag of $T$ gives a normal
series with prime-order factors.

For any normal supplement $N$, the quotient $G/N$ is an
image of $B$, hence a $2$-group. Thus $V\le N$. In $T$ a
subspace supplements $B$ exactly when it contains a point
of $X$. Consequently
the minimal normal supplements are exactly
$N_x=V\rtimes\langle x\rangle$ for $x\in X$.

On the $i$th coordinate factor, $N_x$ acts nontrivially
exactly when $\chi_i(x)=1$. Factors above $V$ are central.
Thus the chief factors of the displayed series recover the
$F_i$ together with empty sets. By the
Jordan--H\"older theorem with operators the other chief factors
give the same conjugation kernels. For the chain construction,
any $J$ not contained in $V$ has $J\cap V\le J^-$ and
$[G,J]\le J\cap V$, so contributes no activity. Within $V$
the invariant subgroups are coordinate sums, since the distinct
sign characters give pairwise nonisomorphic simple summands.
Only individual lines qualify as $J$. A chain contains at most
one such line and each line lies on a maximal chain.
\end{proof}

\section{A binary obstruction for arbitrary stabilizers}\label{sec:binary}

We prove Theorem~B. The issue is to extend the contraction in
Proposition~\ref{prop:fill} by one dimension. This requires
simultaneous control of two available labels. The relevant
freedom comes from endomorphisms of a regular abelian group.

\subsection{A module attached to an irredundant cover}

Let $C$ be any inclusion-minimal infeasible set of size $t$.
Write $R=Z_C$, $Y_i=Z_{C\setminus\{i\}}$ for $i\in C$ and
$S=\prod_{i\in C}Y_i$. Let $\pi$ be the action on the left
cosets of $BR$. This set has more than one element. Each $Y_i$
supplements $B$, and the $Y_i/R$ form an internal direct
product in $S/R$, since the product of the other factors
lies in $Z_i$ and $Y_i\cap Z_i=R$.

\begin{lemma}\label{lem:core}
All $\pi(Y_i)$ coincide with a regular abelian group $A_C$.
The image of each $Z_i$ for $i\in C$ lies in $A_C$.
There is a section between normal subgroups of $B$ isomorphic
to $A_C^{t-1}$ with the diagonal conjugation action.
\end{lemma}
\begin{proof}
The images of the $Y_i$ are pairwise commuting transitive
groups. A permutation centralizing a transitive group is
determined by the image of a single point. Hence two commuting
transitive groups act regularly and are mutual centralizers.
A third forces the first two to agree, making the common group
abelian and self-centralizing. Since $[Z_i,Y_i]\le R$,
we obtain $\pi(Z_i)\le A_C$.

Write $A_C$ additively with its conjugation action by $G$.
The map $S\to A_C^C$ given by the separate projections $\pi(y_i)$
is equivariant and onto. Addition of the coordinates gives
$\pi|_S$. The image of $S\cap B$ lies in the kernel of addition
by regularity, and equals it because $S=Y_i(S\cap B)$ and
addition is injective on the $i$th axis. Both $S\cap B$ and
the kernel of the restricted map are normal in $B$.
\end{proof}

If $\End_G(A_C)$ has two elements, twice the identity is zero
and $A_C$ is elementary abelian of exponent two. This gives
the section in Theorem~B. We prove the slightly stronger
connectivity statement below.

\begin{proposition}\label{prop:strong}
Suppose that for every inclusion-minimal infeasible $C$ there
is a nonzero $G$-module quotient $V$ of $A_C$ with
$|\End_G(V)|>2$. Then $D$ is $(r-1)$-connected.
\end{proposition}

For each such $C$ fix $V$, put $E=\End_G(V)$, and let
$\theta:\pi^{-1}(A_C)\to V$ be the composite projection.
It kills the intersection of its domain with $B$ and maps
every normal supplement in its domain onto $V$ by transitivity.
Let $\eta:S\to V^C$ be the coordinate projection of
Lemma~\ref{lem:core} followed by the quotient on each coordinate.
Then
\begin{equation}\label{eq:eta}
 \sum_i\eta_i=\theta|_S,\qquad \eta(S\cap B)=\ker(\textstyle\sum:V^C\to V).
\end{equation}
The second equality follows by lifting the first $t-1$ coordinates
and setting the last equal to the negative of their sum.
Choose $f_i\in E$ with $\sum_i f_i=1$ and write
$\Gamma_f=\{(f_i v)_i:v\in V\}$. The subgroup
$P_f=\eta^{-1}(\Gamma_f)$ is normal by equivariance. Addition
splits $V^C$ as the direct sum of $\Gamma_f$ and its
complement $\ker(\sum)$. Hence $S=P_f(S\cap B)$ by
\eqref{eq:eta}, so $P_f B=G$. For any $N\in\M$ inside $P_f$,
addition maps $\eta(N)$ onto $\theta(N)=V$ and is injective
on $\Gamma_f$, whence $\eta(N)=\Gamma_f$.

For each $i$, $S\cap Z_i\le\ker\eta_i$ because all factors
other than $Y_i$ lie in $Z_i$ and $Y_i\cap Z_i=R$.
Thus $f_i\ne0$ forces $N\nleq Z_i$. If every $f_i$ is
nonzero, this gives $C\in D$. Such a tuple exists. Use $1$
and opposite pairs for odd $t$, or $x,1-x$ and opposite
pairs for even $t$, with $x\in E\setminus\{0,1\}$.

\begin{lemma}[Varying a minimal supplement]\label{lem:vary}
Let $N\in\M$ be in the domain of $\theta$ and let $J$ be
the normal closure in $G$ of a subgroup of $B$ in $\ker\theta$.
Suppose a $G$-equivariant homomorphism $\varphi:NJ\to V$ kills
$N$ and maps $J\cap B$ onto $V$. For each $0\ne c\in E$
there is $N_c\in\M$ inside $\ker(\varphi-c\theta)$ with
$N_cJ=NJ$ and $\varphi(N_c)=c(V)\ne0$.
\end{lemma}
\begin{proof}
The kernel supplements $B$ because the difference maps
$J\cap B$ onto $V$ and $NB=G$. Choose a minimal supplement
$N_c$ inside it. Since $G=NB$, the image of $J$ modulo $N$ is
generated by $B$-conjugates of the generating subgroup. Thus
$J=(N\cap J)(B\cap J)$. By modularity,
$N_cJ=(N_cJ\cap N)J=(N_cJ\cap N)(B\cap J)$.
Hence $N_cJ\cap N$ supplements $B$ and equals $N$ by minimality.
The last equality follows from $\theta(N_c)=V$.
\end{proof}

\subsection{A minimum cover and one extra label}

\begin{lemma}\label{lem:extra}
Under the hypothesis of Proposition~\ref{prop:strong}, for a minimum cover $C$ and any label $a$, $C\cup\{a\}\in D$.
Consequently every infeasible set of at most $r+1$ labels is in $D$.
\end{lemma}
\begin{proof}
Use the action of Lemma~\ref{lem:core} for $C$.
The containment $S\cap Z_i\le\ker\eta_i$ also lets
$\eta_i$ extend equivariantly by zero on $Z_i$ via
$SZ_i/Z_i\cong S/(S\cap Z_i)$. We use the same notation
for this extension.
Put $L=S\cap Z_a$. If $a\in C$, the graph
construction already gives the result. Otherwise consider the
graphs above with every $f_i$ nonzero. Their additive span is $V^C$.
Indeed fix $x\in E\setminus\{0,1\}$. For odd $r$ use
$(1,x,-x)$ and for even $r\ge4$ use $(1,-1,x,1-x)$,
padding by opposite pairs. Also use the tuples with $1-x$
in place of $x$. Swapping entries and taking differences
gives every pair difference with entries in $x(V)$ or
$(1-x)(V)$, since we can realize the entry differences
$1-(1-x)$ and $1-x$. These images sum to $V$. One graph then
supplies the sum coordinate.
If $\eta(L)\ne V^C$ one graph therefore supplies a minimal supplement active
on $C$ and $a$. The same holds if $L$ fails to supplement $B$.

Suppose then that $L$ supplements $B$ and $\eta(L)=V^C$.
If any one of the preceding minimal supplements for the graphs escapes $L$, we are done.
Otherwise choose one such supplement $M\le L$. Then
$L=M(L\cap B)$ and $\eta(M)$ maps isomorphically onto $V$ by
addition, so $\eta(L\cap B)=\ker(\sum)$.

Start with any minimal supplement $N$ active on $a$,
which exists since empty activity sets were discarded. Call $i$ deficient if
$N\le SZ_i$ and $\eta_i(N)=0$. An inactive index is deficient, so if none is deficient
we are done. Otherwise choose a deficient $i$ and any $j\ne i$ in $C$.
Then $N$ lies in the domain of $\theta$ because $\pi(SZ_i)\le A_C$.
Let $D_{ij}\le V^C$ consist of the vectors with entries
$v,-v$ at $i,j$ and zero elsewhere. Define
\[
 J=\big\langle (L\cap B)\cap\eta^{-1}(D_{ij})\big\rangle^G,
\]
where the superscript denotes normal closure. We have $J\le L$.
Equivariance and $\eta(L\cap B)=\ker(\sum)$ give
$\eta(J\cap B)=\eta(J)=D_{ij}$. Thus $\theta(J)=0$ and
$\eta_i(J\cap B)=V$. Apply Lemma~\ref{lem:vary} with
$\varphi=\eta_i$ on $NJ\le SZ_i$.
As $J\le Z_a$ and $N_cJ=NJ$, all $N_c$ remain active on
$a$. The index $i$ ceases to be deficient since $\eta_i(N_c)=c(V)\ne0$.
Since $N_cJ=NJ$ and $J\le S$, containment in each $SZ_k$ is
unchanged. For $k\notin\{i,j\}$ the coordinate $\eta_k$ kills
$J$, so deficiency is unchanged. If $N\le SZ_j$ and
$\eta_j(N_c)=0$, writing $n=n_c u$ with $u\in J$ gives
\[
        \eta_j(n)=\eta_j(u)=-\eta_i(u)=c\theta(n).
\]
At most one endomorphism can give this equality on $N$ since $\theta(N)=V$.
Thus some choice strictly reduces the number of deficient indices.
Iteration proves the first claim. An infeasible set of size at
most $r+1$ either contains a minimum cover or is itself
inclusion-minimal infeasible of size $r+1$. In the latter
case apply the graph construction after \eqref{eq:eta}.
\end{proof}

\subsection{Two simultaneous extensions}

We retain the hypothesis of Proposition~\ref{prop:strong} and use availability as defined in Section~\ref{sec:exchange}.

\begin{lemma}\label{lem:double}
Under the same hypothesis, suppose $U\in D$ and $U\cup\{a,b\}$ is feasible, with distinct $a,b$
both available at $U$. Then $U\cup\{a,b\}\in D$.
\end{lemma}
\begin{proof}
Choose an inclusion-minimal feasible $W\supseteq U$ becoming infeasible
upon adding at least one of $a,b$, say $b$. Choose $h\in W\setminus U$
and put $X=Z_{W\setminus\{h\}}$, $Y=Z_h$, $Z=Z_b$.
Their pairwise intersections supplement $B$, while the triple
does not. Also $X\cap Z_a$ supplements $B$ by minimality.
By Lemma~\ref{higher:extend}, $U\cup\{a\}\in D$.
If $X\cap Z_a\cap Z$ fails to supplement, the same lemma using
$(W\setminus\{h\})\cup\{a\}$ as witness finishes the proof.

Otherwise take a minimal supplement $N$ active on $U\cup\{a\}$.
We need only handle $N\le Z$. Choose an inclusion-minimal
cover $C\subseteq W\cup\{b\}$. It contains both $h$ and $b$
since deleting either leaves a feasible family. Use the action of Lemma~\ref{lem:core}. Then $X\cap Y\le Z_{C\setminus\{b\}}$ and
$X\cap Z\le Z_{C\setminus\{h\}}$ both map onto $A_C$ by supplementation. Also $Z=Z_b$ maps into this group
by centralizing the image of the first axis.
For the rest of this lemma put $P=X\cap Y$, $Q=X\cap Z$
and $S=PQ$. The quotient
\[
 NS/NQ\cong P/(P\cap NQ)
\]
defines an equivariant homomorphism $\varphi:NS\to V$ equal
to $\theta$ on $P$ and zero on $NQ$, since
$P\cap NQ\le P\cap Z\le Z_C$. Moreover $NS\cap Z=NQ$,
by the same containment $P\cap Z\le Q$. Thus nonzero
$\varphi$-image forces activity at $b$. Since $Q$ supplements
$B$, we have $S=Q(S\cap B)$ and $\varphi(S\cap B)=V$.

Take $L=S\cap Z_a$. If $\varphi(L)=V$,
then $\varphi(L\cap B)=V$ since
$X\cap Z\cap Z_a$ supplements $B$ and is killed by $\varphi$.
Apply Lemma~\ref{lem:vary} to the normal closure of $L\cap B$.
It preserves all activities on $U\cup\{a\}$ and forces activity at $b$.

If $V_0=\varphi(L)<V$, apply the calculation instead to the
normal closure $J$ of $S\cap B$. All choices preserve activity
on $U$ and force activity on $b$. Modulo $V_0$ the restriction
$\varphi|_S$ extends to a homomorphism $\psi:SZ_a\to V/V_0$
killing $Z_a$. If $N_c\le Z_a$ then $N\le SZ_a$ and writing
$n=n_c u$ with $u\in J$ gives
\[
              \psi(n)=\varphi(u)+V_0=-c\theta(n)+V_0.
\]
For the quotient map $q:V\to V/V_0$, the composites
$q\circ c$ with $0\ne c\in E$ cannot all agree. For $x\ne0,1$ the maps from $x$ and $1-x$
sum to that from $1$, which is nonzero. Since $\theta(N)=V$,
some choice therefore preserves activity on $a$ too.
\end{proof}

\subsection{Comparing the contractions}

\noindent We continue under the hypothesis of Proposition~\ref{prop:strong}.
Let $K$ be the barycentric subdivision of the $(r-2)$-skeleton
of $D$. Each vertex represents a nonempty feasible face $S$ of $D$. Fix $x(S)\in S$
as a simplicial approximation to the inclusion. For a total order
$<$ on all labels let $b_<(S)$ be the first available label,
also allowing $S=\varnothing$. Availability decreases under
inclusion and is always nonempty at a feasible set because the
entire family is infeasible.

Attach a cone at the upper end of the standard triangulated
prism $K\times[0,1]$. Use $x(S)$ on the lower end, $b_<(S)$
on the upper end and $b_<(\varnothing)$ at the cone point.
We claim this defines a simplicial nullhomotopy and that two
orders differing by an adjacent transposition give contiguous
maps relative to the lower end.

To verify both claims consider a flag
$S_0\subsetneq\cdots\subsetneq S_t$ of feasible faces of $D$ of size
at most $r-1$, allowing the empty set first. For each $j$ we
must see that $S_j$ together with the selected labels on
$S_j,\ldots,S_t$ for both orders forms a face. This includes
the cone simplices by starting with the empty set. For prism
simplices the lower-end images through position $j$ belong
to $S_j$. Treat the interchanged adjacent labels as a single
block, keeping other labels in singleton blocks. The first
available block is the same for both orders and is nondecreasing
along the flag. Thus there are at most $t-j+2$ distinct selections
and the total size is at most $|S_t|+2\le r+1$.

Adjoin the selected blocks in order, using only the selected
members in each block. At the first occurrence $S_m$ of a
block, all its selected members are available there, since
availability only decreases. All earlier selections precede
this block, hence may be added to any feasible superset of
$S_m$ while keeping feasibility. In particular one may add them
to the witness for each member's availability, as in the proof
of Proposition~\ref{prop:fill}. Thus the members are available
at the current set consisting of $S_j$ and the earlier selections
whenever it is feasible. If the final set is infeasible,
Lemma~\ref{lem:extra} already proves the claim. Otherwise every
step is feasible, so Lemma~\ref{higher:extend} for singleton
steps and Lemma~\ref{lem:double} for double steps prove the
claim by induction. This proves contiguity.

\begin{proof}[Conclusion of the proofs of Proposition~\ref{prop:strong} and Theorem B]
Fix one of these contractions of $D^{(r-2)}$, including the
straight-line interpolation from the actual inclusion to $x$.
It gives a map from the cone on this skeleton to $D$, equal to
the inclusion on the base. For each face $\sigma$ of size $r$,
this prescribes a map on the boundary of the cone on $\sigma$,
by using the inclusion on $\sigma$ itself.

If $\sigma$ is feasible, extend the approximation by choosing
$x(\sigma)\in\sigma$. The same one-order formula extends
over the cone on $\sigma$. Indeed the flag bound is now
$|\sigma|+1\le r+1$, and the proof only needs singleton steps.
If $\sigma$ is infeasible, change to an order placing its
labels first. For any proper subset, including the empty set,
a label in $\sigma$ is available by adding the remaining
members until feasibility fails. Thus the changed boundary
map lands in the simplex on $\sigma$ and extends. Adjacent
transpositions connect the orders, and the comparison above
is relative to the base. The original boundary map is
therefore nullhomotopic and extends with its prescribed values.

Two such cones meet along the cone on their common face, or
just at the apex. The original contraction prescribes the map
on each intersection. Gluing the extensions
contracts the inclusion of the $(r-1)$-skeleton, which proves
Proposition~\ref{prop:strong} by cellular approximation.
If this connectivity fails, some $C$ has only two equivariant
endomorphisms even on $A_C$ itself. Lemma~\ref{lem:core}
gives Theorem~B since $t\ge r$. In particular a section
as in that theorem cannot occur if a Sylow $2$-subgroup of $B$
is cyclic, since every $2$-group section would then be cyclic.
\end{proof}

\section{A dimension filtration for coset complements}\label{sec:cosets}

We now turn to Theorem~C. Its proof is independent of the
comparison of contractions in Section~\ref{sec:binary}.
The first step replaces minimal normal supplements by points of
one finite nilpotent group. A point may represent the same
supplement as another point, which does not affect either test.

\begin{lemma}[Parametrization]\label{lem:param}
If $B$ is nilpotent, there exist a finite nilpotent group $X$
and a surjection $u:X\to\M$ such that the inverse image of
$\{N\in\M:N\le Z\}$ is empty or a left coset in $X$ for every
$Z\trianglelefteq G$.
\end{lemma}
\begin{proof}
Let $R$ be the intersection of all members of $\M$. Then
$G/R$ embeds in a product of quotients $G/N$, each an image
of $B$, so it is nilpotent. All normal supplements contain
$R$. They correspond under passage to the quotient, and any
$Z$ missing part of $R$ gives the empty set. Subgroups of
a finite nilpotent group split over its Sylow factors, so we
can take products of independent parametrizations on these
factors.

Let $P$ be one such $p$-group, with subgroup $B_0$ from $B$.
Put $H=B_0\Phi(P)$, where the Frattini subgroup
$\Phi(P)=[P,P]P^p$ is the intersection of the maximal subgroups.
In particular $H$ is normal, since $P/\Phi(P)$ is abelian.
Choose lifts $x_1,\ldots,x_s$ of a basis of $P/H$.
Map $(h_i)\in H^s$ to the normal closure $N$ of the $x_i h_i$
in $P$. The image of $N$ in $P/\Phi(P)$ is a complement to
$H/\Phi(P)$. Therefore $NB_0\Phi(P)=P$. A proper
$NB_0$ would lie in a maximal subgroup containing $\Phi(P)$,
so $NB_0=P$. The elementary abelian quotient
$N/[N,P]N^p$ is generated by the $s$ entries and surjects
onto $P/H$ of rank $s$. This map is therefore an isomorphism.
Any proper $P$-normal subgroup of $N$ lies in a maximal
proper $P$-normal subgroup $D$ of $N$. Since $N/D$ is minimal
normal in the $p$-group $P/D$, it is central of order $p$.
Thus $D$ contains $[N,P]N^p$ and misses part of $P/H$.
This proves minimality. Conversely any minimal normal supplement
contains lifts of the chosen basis, and equals their normal
closure. Containment in a normal subgroup $Z_0$ requires
$x_i h_i\in Z_0$ for each $i$, giving an empty set or a product
of cosets of $H\cap Z_0$. When $s=0$, $B_0=P$ and
the empty tuple gives the trivial subgroup. Taking products
and then inverse images in $G$ proves the assertion.
\end{proof}

For the remainder of the proof allow arbitrary nonempty proper
left cosets $A_i=x_iH_i$ in a finite nilpotent group $X$,
without assuming $H_i$ normal. We also allow nonempty proper
affine flats $A_i$ with direction spaces $H_i$ in a
finite-dimensional affine space $X$ over a finite field. Define
\begin{align}
 \Delta&=\bigcup_i 2^{X\setminus A_i},&
 D&=\{S\subseteq I:\bigcup_{i\in S}A_i\ne X\},&
 r&=\min\{|S|:\bigcap_{i\in S}A_i=\varnothing\}.
 \label{eq:cosets}
\end{align}
The minimum of an empty collection is infinity. For the pullbacks
in Lemma~\ref{lem:param}, surjectivity preserves $D$ and $r$
and hence the homotopy type of $\Delta$. The exclusions on $A_i$
hold because $r\ge3$ and empty activity sets have been removed.
Assume $I\ne\varnothing$. Put $H_J=\bigcap_{j\in J}H_j$, taking $H_\varnothing$ to be
the whole group or the ambient direction space, and
\[
 q(J)=
 \begin{cases}
 \ell([X:H_J])&\text{for cosets},\\
 \operatorname{codim}H_J&\text{for affine flats},
 \end{cases}
 \qquad q(\varnothing)=0,\qquad d=q(I),
\]
where $\ell$ counts prime factors with multiplicity. We will
use the rank function to avoid the sets $A_i$ simultaneously.
A single label can have rank greater than one, even though it
contributes only one vertex to $D$.

\begin{theorem}[Dimension filtration]\label{thm:dim}
For \eqref{eq:cosets}, with no restriction on $r$, the complexes $\Delta,D$ are $(d-2)$-connected. Here $(-1)$-connected means nonempty.
For integers $a\ge0$ put
\[
 f(J)=|J|-q(J),\qquad
 \delta(S)=\max_{J\subseteq S}f(J),\qquad
 D_a=\{S\in D:\delta(S)\le a\}.
\]
Then $D_0$ is a matroid independence complex, either contractible
or homotopy equivalent to a wedge of $(d-1)$-spheres.
For each integer $a>0$, up to homotopy $D_a$ is obtained from $D_{a-1}$ by
attaching cells of dimension $d+a-1$. In particular only the
first step can impose relations on $\widetilde H_{d-1}(D_0)$
in computing $\widetilde H_{d-1}(D)$.

In the nilpotent case one may also choose any one prime $p$
and use the stronger rank function
\[
               q^*(J)=q(J)+(p-2)\ind_{p\mid [X:H_J]}
\]
in place of $q$ throughout, with $d^*=q^*(I)$ in place of $d$.
\end{theorem}

\begin{proof}
The function $q$ is nondecreasing and submodular. In the affine case
this follows by taking sums of annihilator spaces. In the group case
work in each Sylow factor, using
$H_JH_K\subseteq H_{J\cap K}$ and
$|H_JH_K|=|H_J|\,|H_K|/|H_{J\cup K}|$ in that factor.
The extra summand in $q^*$ is submodular too, as its indicator
detects meeting the set of labels proper in the $p$-factor.
In the proof use $q$ for either choice of rank.
Thus $f$ is supermodular. Call a set independent if $\delta=0$.
The resulting matroid is the classical construction of
Edmonds and Rota \cite[Proposition~11.1.1]{Oxley}. We recall
the short augmentation argument to identify the tight sets
needed below. In an
independent set $S$ the tight subsets $J$ with $f(J)=0$ are closed
under union, so have a largest member $C$. For $i\notin S$,
extension by $i$ fails exactly when $q(C\cup\{i\})=q(C)$.
Indeed, a violation must occur on $J\cup\{i\}$ with $J\subseteq S$
tight and no increase in $q$, by integrality. Submodularity
then gives no increase on $C\supseteq J$. Conversely $C$ itself
detects failure in this case. If no element of $S'\setminus S$
extends $S$, all those elements together leave $q(C)$ unchanged.
For an independent $S^\prime$, applying the independence inequality in $S'$ to $(S'\cap C)\cup(S'\setminus S)$ gives
$|S'|\le |C|+|S\setminus C|=|S|$, proving augmentation.

\smallskip
\noindent\textit{Avoidance.} We verify that every independent set $S$ can be avoided, meaning
that some point lies outside every $A_i$ for $i\in S$.
In the affine case the inequalities are precisely Rado's
criterion for independent representatives of the annihilators
$H_i^\perp$ in the linear dual
\cite{Rado} (see also \cite[Theorem~11.2.2]{Oxley}). After choosing an origin in $X$, choose
one form from each annihilator so that the forms are linearly
independent. Prescribe for each form a value different from
its constant value on $A_i$. Independence makes these equations
simultaneously solvable.

For cosets we give a separate proof that also handles the prime
weight. Induct on $|S|$, allowing empty restrictions to be omitted. The empty set and
singletons are immediate. If a proper nonempty $J\subset S$ is tight,
first avoid $J$ at a point $x$. Throughout $xH_J$
these avoidances persist. On this space the remaining nonempty
restrictions are cosets or flats with rank function
\[
                         q_J(U)=q(J\cup U)-q(J).
\]
Indeed $A_i\cap xH_J$, if nonempty, is a translate of
$H_i\cap H_J$. The unweighted rank of $U$ is now
$\ell([H_J:H_{J\cup U}])$. With the weight at $p$, the
additional $p-2$ occurs precisely when
$p\nmid[X:H_J]$ and $p\mid[H_J:H_{J\cup U}]$.
Thus the contracted rank is of one of the two allowed kinds.
Since $q(J)=|J|$, we have $q_J(U)\ge |U|$ for $U\subseteq S\setminus J$.
In particular a restriction cannot fill $xH_J$. Apply induction.

Suppose there is no proper nonempty tight set. In the unweighted
case choose $i\in S$ and a maximal subgroup containing $H_i$.
It is normal of prime index by nilpotence.
In the weighted case, if any label in $S$ is proper in a Sylow
factor for a prime different from $p$, choose that label and take
the prime index subgroup in that factor, retaining all other factors.
Work in a translate disjoint from $A_i$. Every remaining nonempty
subfamily $U$ of nonempty restrictions has rank at least
$q(U)-1\ge |U|$, since intersecting its common direction with
the new subgroup can only decrease that direction
and the extra summand is unchanged. More precisely, for
the chosen subgroup $M$ of prime index,
$[M:M\cap H_U]=[X:H_U]/[X:MH_U]$ with
$[X:MH_U]$ equal to one or $[X:M]$. In particular no surviving
restriction fills the translate. Apply induction again.

The remaining weighted case reduces to a $p$-group by
discarding factors on which every label in $S$ is full. If any $H_i$
has index $p$, take $M=H_i$. There are at most $p-1$ labels
in $S$ with subgroup $M$, by independence. Choose a translate
of $M$ avoiding all of them. If none has index $p$, take any
index $p$ subgroup $M$ containing one $H_i$ and a translate
avoiding that $A_i$. In either case the nonempty restrictions
are all proper, since a proper subgroup containing $M$ equals $M$.
Thus the extra summand remains unchanged on all nonempty
subfamilies of surviving labels. The same rank estimate
applies, so induction finishes the avoidance argument.

For $C\in D$, choose $x$ outside the $A_i$ for $i\in C$.
Restrict to $xH_C$ (or $x+H_C$), where these avoidances persist.
A set independent for $q_C$ on $I\setminus C$ remains independent
after empty restrictions are dropped, and a full restriction
would have contracted rank zero. Applying avoidance here shows
that every such set can be adjoined to $C$ in $D$.

\smallskip
\noindent\textit{Topology of a layer.} The independence complex for such a rank function
with total value $d$ is a cone or a wedge of $(d-1)$-spheres.
If a basis $S$ has size less than $d$, its largest tight set
$C$ is proper in $S$ since $q(C\cup(I\setminus S))=q(C)$.
The same equality forces every basis to contain $S\setminus C$,
since at most $|C|$ elements of a basis can lie in
$C\cup(I\setminus S)$. Thus $S\setminus C$ supplies a cone
vertex. Otherwise the matroid has rank $d$, and one can
apply the usual matroid induction.
In rank one the nonloops give a discrete space. A coloop gives
a cone. Deleting any nonloop which is not a coloop preserves
rank, and its link is the independence complex of the contraction,
of rank one less. By induction its inclusion into the deletion is
nullhomotopic by connectivity, so adjoining its cone adds the
suspension of the link as a wedge summand. In rank zero use the
complex consisting only of the empty face. This reasoning also
applies to each $q_C$, allowing loops.

For $\delta(S)=a>0$, supermodularity makes the maximizers of $f$
in $S$ closed under intersection. Let $C$ be the smallest one.
Then $f(C)=a$ and $f(C')<a$ for every proper subset $C'$.
The sets with this same smallest maximizer are precisely
\[
               C\cup U,\qquad U\in M_C,
\]
where $M_C$ is the independence complex for $q_C$. Indeed the
inequalities for supersets of $C$ give independence, and conversely
for $C'\subseteq C$ and $U'\subseteq U$,
\[
 f(C'\cup U')-f(C')\le f(C\cup U')-f(C)
             =|U'|-q_C(U')\le0.
\]
The first inequality is supermodularity and the last is
independence in the contraction. The avoidance argument ensures membership
in $D$ whenever $C\in D$. Consequently a face containing $C$ in this layer has
smallest maximizer $C$. If one drops a member of $C$ from
$C\cup U$, the displayed inequality forces a strictly smaller
maximum. Thus each such $C$ contributes the pair
\[
             (2^C*M_C,\ \partial 2^C*M_C),
\]
with different pieces meeting only in the earlier layer.
The first space is contractible. The second is contractible or
a wedge of spheres of dimension $|C|+d-q(C)-2=d+a-2$,
using $\partial 2^C$ itself when $M_C=\{\varnothing\}$.
Here $|C|\ge2$ since singletons have rank at least one.
The inclusions are simplicial cofibrations, so attaching each
pair has the homotopy type of coning off its second space.
A contractible attaching space makes no change, and coning
off a wedge of spheres amounts, up to homotopy, to attaching
one cell per sphere. This includes dimension-zero spheres.
Only $a=1$ can introduce a boundary in degree $d-1$.
All layers remain $(d-2)$-connected.
\end{proof}

\section{Which cosets can contribute in degree \texorpdfstring{$r-1$}{r-1}?}\label{sec:reduce}

We will use the following constraint with the unweighted rank.

\begin{lemma}\label{lem:budget}
If $3\le r<\infty$ then $d\ge r-1$ and
$q(J)\le d-r+1+|J|$ for every $J\subseteq I$.
\end{lemma}
\begin{proof}
No family of size at most $r-2$ can have rank $d$.
Its intersection would be one translate of $H_I$. Meeting each
remaining $A_i$ would force containment in all of them.
Starting at any $J$, as long as rank is below $d$, some label
increases it by at least one. Thus $|J|+d-q(J)\ge r-1$.
\end{proof}

\begin{proposition}\label{prop:reduce}
For a family of cosets in a finite nilpotent group with
$3\le r<\infty$, nonvanishing of $\HH_{r-1}(\Delta)$ implies
$[X:H_I]=2^r$. In this case one can put binary affine
coordinates on the \emph{set} of left cosets $X/H_I$ in which
all the $A_i$ descend to affine flats.
\end{proposition}
\begin{proof}
Write $m=[X:H_I]$, so $d=\ell(m)$. Each coset is a product
over Sylow factors. Some Sylow $p$-factor witnesses an empty
intersection of $r$ projected cosets, and no fewer suffice there.
Discarding full projections and applying Lemma~\ref{lem:budget}
in that factor yields $v_p(m)\ge r-1$.
For nonvanishing, Theorem~\ref{thm:dim} requires
\[
              d+t-2\le r
              \qquad\text{for each prime }t\mid m.
\]
Thus $m$ equals $2^{r-1}$, $2^r$ or $3^{r-1}$.
Indeed in the mixed case $d\ge r$ and some $t$ is odd.
Discard all Sylow factors on which every projection is full,
retaining just the $p$-group.

If $d=r-1$, each subgroup has prime index by
Lemma~\ref{lem:budget} and is therefore normal.
The embedding in the product of these quotients exhibits
$X/H_I$ as elementary abelian, with the inactive sets affine
hyperplanes. The binary case has zero in degree $r-1$ as follows. Homogenize the affine space
as $\lambda=1$ in dimension $r$. Write each hyperplane as
$e_i=0$ using a linear form on that space. A subsystem is
inconsistent exactly when its forms span $\lambda$.
A shortest expression $\lambda=e_1+\cdots+e_r$ gives a basis.
Any further form of weight at least two in this basis would
shorten the expression. Thus after removing duplicate labels
there are only $r$ vertices in the nerve, giving zero in
degree $r-1$. Deleting duplicates in any of these families
preserves $\Delta$ and $r$.

In the ternary case homogenize as before and choose a basis
$e_1,\ldots,e_r$ from a minimum expression for $\lambda$,
normalizing so $\lambda=\sum_i e_i$. Each label is a line.
No nonzero vector on a label line has two coordinates equal to
the same nonzero scalar, since after rescaling one could shorten
the expression by removing both basis terms. Thus after discarding
duplicates the extra labels are $e_i-e_j$. They form a matching
on $[r]$, since
\[
           (e_j-e_i)+(e_k-e_i)=e_i+e_j+e_k
\]
would shorten the expression if two pairs met.
Simultaneous activity on the full label set requires
nonzero coordinates summing to one and unequal entries on
matched pairs. If any coordinate is
unmatched, these requirements are consistent. Each pair sums to
zero and any positive number of signs in $\mathbb F_3$ can sum
to one. Otherwise there is a perfect matching and every proper
subset of the labels can be active together. Indeed on one pair
one can achieve sum one by omitting either a nonzero test or the
inequality test, while all other pairs have opposite signs.
The nerve is then a boundary sphere of dimension $r+r/2-2>r-1$
since $r\ge4$ is even. Both cases give zero in degree $r-1$.

It remains to treat a $2$-group with $[X:H_I]=2^r$. We show
that all marked cosets become affine flats in a single binary
coordinate system on the left coset set $X/H_I$. No normality
of $H_I$ is presumed. Write $J=H_I$. By
Lemma~\ref{lem:budget}, the indices of the $H_i$ are two or four.
For any two labels the intersection has index at most eight.
This is the bound $q(\{i,j\})\le3$ in Lemma~\ref{lem:budget}. Thus distinct index four subgroups
meet in index eight in $X$.

Let $\mathcal A$ be the set of distinct index four subgroups in
the family, and $K$ the intersection of all index two subgroups
in the family, taking $K=X$ when none occur. Then $X/K$ is
elementary abelian. If $\mathcal A$ is empty we are done.
Put $C_0=\bigcap\mathcal A$. Suppose first that
$[X:C_0]\le8$, which includes the case $|\mathcal A|=1$.
Then $J=C_0\cap K$.
As a set, $X/J$ is the fiber product
\[
                (X/C_0)\times_{X/C_0K}(X/K).
\]
Indeed a pair of left cosets agreeing modulo $C_0K$ has nonempty
intersection since $K$ is normal, and the intersection is one
left coset of $J$. The map $X/C_0\to X/C_0K$ has fibers of equal
power-of-two size, so choose binary coordinates on $X/C_0$ making
this map a linear projection to the elementary abelian group
$X/C_0K$. The fiber product is now a binary vector space.
Each specified coset of an index four subgroup pulls back from
one or two points of $X/C_0$, hence from an affine flat. The
other marked cosets pull back from affine hyperplanes of $X/K$.

Suppose now that $[X:C_0]>8$. Take distinct $A,B\in\mathcal A$
and put $C=A\cap B$. Since $[X:C]=8$, some $L\in\mathcal A$
fails to contain $C$. In each $U\in\mathcal A$,
the intersections $U\cap H_i$ have index at most two in $U$.
Thus $J$ is normal in every $U$ and $U/J$ is elementary abelian.
Work modulo $J$ in the group generated by $\mathcal A$.
The two hyperplanes $L\cap A,L\cap B$ in $L$ are distinct,
since equality would force them to equal $C$. Choose
$a\in(L\cap A)\setminus C$ and $b\in(L\cap B)\setminus C$.
Then $A=\langle C,a\rangle$, $B=\langle C,b\rangle$ and
$[a,b]\in J$ since $L/J$ is abelian. Also $C$ is central
modulo $J$ in both $A$ and $B$. Thus $T=AB$ is a subgroup
and $T/J$ is elementary abelian. We have $[X:T]=2$, and
$L\le T$ because the two distinct hyperplanes generate $L$.
If $U\in\mathcal A$ were not contained in $T$, then
$U\cap A$ and $U\cap B$ would both equal $U\cap T$, by their
indices in $U$. Their common value must be $C$. This would
give $U\cap L\le C\cap L$ despite
$[X:U\cap L]=8<[X:C\cap L]$.
All members of $\mathcal A$ therefore lie in $T$.

The marked cosets of the index four subgroups lie in a single translate
$xT$, since any two intersect by $r\ge3$. Choose $g\notin T$
and identify $X/J$ with $\mathbb F_2\times T/J$ by
$(b,tJ)\mapsto xg^btJ$. On the slice $b=0$ the index four
conditions are affine. Each index two condition is affine on
the whole space by evaluating its binary character on $xg^bt$.
The choices only use the left coset set.
At no point is $J$ required to be normal in $X$.
\end{proof}

\section{The binary rank spectrum}\label{sec:ranks}

We return to $3\le r<\infty$. For binary affine
flats in \eqref{eq:cosets} we prove \eqref{eq:list}, freeness and
the positive-rank homotopy assertion. Together with
Lemma~\ref{lem:param} and Proposition~\ref{prop:reduce}, this
will give the upper bounds of Theorem~C. The examples realizing
all ranks use only hyperplanes.

\subsection{Normal forms from a shortest expression}

Quotient by the common direction, which preserves the nerve and
the covering number, so $\dim X=d$. Theorem~\ref{thm:dim} gives vanishing
for $d>r$. Homogenize by writing $X=\{x\in T:\lambda(x)=1\}$
with $\dim T=d+1$. Let $W_i\le T^*$ consist of the forms vanishing
on $A_i$. Then
\[
 \dim W_i=q(\{i\}),\qquad
 \lambda\notin W_i,\qquad
 r=\min\{|J|:\lambda\in\sum_{i\in J}W_i\},\qquad
 \sum_{i\in I}W_i=T^* .
\]
A common zero of the forms in the sum can be normalized
to have $\lambda(x)=1$ precisely when $\lambda$ is outside
the sum. This proves the formula for $r$. The last equality
uses the common direction reduction.
Indeed the common annihilator of the $W_i$ inside
$\ker\lambda$ is the common direction, now zero. Outside
$\ker\lambda$ it is empty by inconsistency. The label $i$ is active at $x$ if some member of $W_i$ takes value
one at $x$. If $W_i\le W_j$, then the activity set for $i$ lies in that
for $j$. Discarding $i$ preserves $\Delta$ and $r$. Retain
one copy in case of equality.

Choose a shortest expression $\lambda=e_1+\cdots+e_r$, with
$e_i$ belonging to distinct label spaces after relabeling. The
$e_i$ are linearly independent. In $E=\langle e_1,\ldots,e_r\rangle$
the only nonzero vectors belonging to any label space are the $e_i$,
since a sum of two or more could otherwise be replaced by one vector.
Repeated use of the same label can always be combined inside its
space. If $d=r-1$, this leaves only $r$ distinct labels, giving
zero in degree $r-1$.

Now $d=r$. Choose $y\in T^*\setminus E$. The remaining vectors
in the union of the spaces are
\[
                  y+v\quad(v\in V),\qquad
                  \varnothing\ne V\subseteq E\cong\mathbb F_2^r .
\]
Two offsets in $V$ have Hamming distance at most two, since a
larger difference would shorten the expression for $\lambda$.
By Lemma~\ref{lem:budget} each label has dimension at most two.
Every two-dimensional label consists, apart from zero, of
$y+v,y+v',e_i$ for an adjacent pair $v,v'$ differing at $i$.
Thus the system is specified by $V$ and a subset of marked edges
in its cube graph. Start with singleton forms $e_i$ and $y+v$,
add these two-dimensional labels and discard redundant singletons.
Conversely every such system has covering number $r$.
Each $e_i$ remains in some label space after the deletions,
so we still have an expression using at most $r$ labels.
In any expression for $\lambda$ with one vector per label,
the vectors outside $E$ occur in pairs. A pair contributes at
most two nonzero coordinates in $E$ and each vector in $E$
contributes at most one. Thus at least $r$ labels are needed.

Changing $y$ translates $V$. Up to translation and coordinate
permutation the possibilities are
\[
\begin{array}{ll}
 \text{star}&\{0,e_1,\ldots,e_s\},\quad 0\le s\le r,\\
 \text{punctured star}&\{e_1,\ldots,e_s\},\quad 2\le s\le r,\\
 \text{square}&\{0,e_1,e_2,e_1+e_2\},\\
 \text{tetrahedron}&\{0,e_1+e_2,e_1+e_3,e_2+e_3\}.
\end{array}
\]
Indeed, in the presence of an edge translate it to $0,e_1$.
Every further offset is $e_j$ or $e_1+e_j$ with $j\ne1$.
Mixing the two forms forces a single common $j$, giving a square.
With no edge, translate one point to zero. The remaining supports
are pairwise intersecting pairs. They have a common point or are
the three edges of a triangle, yielding the punctured star or the tetrahedron after translation. A singleton is a star.

\subsection{Hyperplanes and the rank table}\label{sec:ranktable}
First suppose no edge is marked. For a singleton form $\chi$,
activity means
$(\chi+\lambda)(x)=0$ on $\lambda(x)=1$. Thus a collection
is a face precisely when the corresponding shifted forms
do not span $\lambda$. Let $M$ be the pointed matroid of rank $r+1$ represented
by the shifted forms and the distinguished element
$e$ represented by $\lambda$. In the convention of
\cite[Section~3]{Swartz},
\[
 D=\mathcal S(M,e)=\{J\subseteq I:e\notin\cl_M(J)\}.
\]
This fixes a duality convention. The minimal nonfaces are
the circuits through $e$ with $e$ removed. In the presentation
by complements of sets containing a port
\cite{Ports,Chari}, one uses the dual matroid for this
description. In the convention displayed above, the classical
Steiner complex theorem \cite[Theorem~3.1]{Swartz} gives a
wedge of $(r-1)$-spheres with multiplicity the beta invariant.

Here one can also see the dimension bound directly. Close a
nonempty face under all activity hyperplanes containing its
common intersection. This increasing idempotent map of the face
poset induces a homotopy equivalence onto its image, since
it is pointwise above the identity. Strict chains in the image
give strictly descending chains of nonempty affine intersections
starting in dimension at most $r-1$. The resulting order complex
therefore has dimension at most $r-1$. Combined with
Theorem~\ref{thm:dim}, this proves concentration and freeness
independently of the Steiner complex formula.
To compute the top homology rank put $x_i=e_i(x)$, so $\sum x_i=1$.
For $J\subseteq V$ let $a_J$ be the sum of $(-1)^{|U|}$ over
$U\subseteq [r]$ for which $x_i=1$ on $U$ extends to a solution
with the values $v(x)$ constant on $J$. This is exactly the
condition for simultaneous activity of $U$ and the extra labels
in $J$, since $y(x)$ is free. The reduced Euler characteristic
therefore gives the rank
\[
                         (-1)^r\sum_{J\subseteq V}(-1)^{|J|}a_J .
\]
With $t$ specified coordinates forced zero and no other restriction,
the alternating sum is $-\ind_{r-t>0,\ r-t\ {\rm even}}$.
Indeed among the remaining coordinates every proper subset can
be prescribed one, and the full subset works just for odd size.
For $t\ge1$ coordinates required to be equal, the sum is
$-\ind_{r\ {\rm even},\ t\ {\rm odd}}$. For odd $r$ all ones
works. For even $r$ the terms omitting any free coordinate cancel
by summing over the equal block. If all free coordinates are
prescribed, only odd $t$ works and the block is forced zero.

In a star, $J$ containing the centre and $t$ leaves forces $t$
zeroes. A nonempty set of $t$ leaves alone requires equality on
$t$ positions. The punctured star has only the second type besides
the empty set. In the square, four pairs force one zero and two
pairs force two equal coordinates. Any three or four corners force
two zeroes. In the tetrahedron pairs require equality on two
coordinates, and three or four vertices require equality on three.
For clarity, let $Z(t)$ and $E(t)$ denote the two alternating
sums for forced zeroes and for equality, respectively.
In a star the empty set and the centre alone cancel.
The rank is therefore
\[
 (-1)^r\sum_{t=1}^s(-1)^t\binom{s}{t}\big(E(t)-Z(t)\big).
\]
For the punctured star the centre is absent, leaving
$(-1)^r[Z(0)+\sum_{t=1}^s(-1)^t\binom{s}{t}E(t)]$.
For the square the corresponding expression is
$(-1)^r[-3Z(0)+4Z(1)+2E(2)-3Z(2)]$.
For the tetrahedron it is $(-1)^r[-3Z(0)+6E(2)-3E(3)]$.
These counts give
\[
\begin{array}{c|cc}
 V & r\text{ odd}&r\text{ even}\\ \hline
 \text{star},\ s=0&0&0\\
 \text{star},\ s\ge1&2^{s-1}-\ind_{s=r}&2^s-1-\ind_{s=r}\\
 \text{punctured star}&0&2^{s-1}-1\\
 \text{square}&4&6\\
 \text{tetrahedron}&0&6 .
\end{array}
\]
These already give the asserted lists. For instance, at $s=r$ the term with all leaves and the centre
has every $x_i$ forced to zero. This violates $\sum x_i=1$ and
accounts for the subtraction of one in the star row.

\subsection{Marked stars}
An edge label is active when at least one endpoint form
takes the value one. It replaces both endpoints and their sum
as singleton tests. Let $P\subseteq [s]$ index the $h>0$ marked edges. There are $r$
base labels, testing $x_i=1$ for $i\notin P$ and testing
$(x_i,y(x))\ne(0,0)$ for $i\in P$. For $i\in[s]\setminus P$
there is also the test $y(x)+x_i=1$. If $r$ is odd, all labels
are active at $x_i=1,\ y(x)=0$. For even $r$ split $D$ into
the two subcomplexes represented by $y(x)=0,1$ respectively.
In the first the extra tests duplicate their base tests and a
set is allowed exactly when it misses a base index entirely.
Merging duplicates gives a homotopy equivalence onto the boundary
of the simplex on $r$ indices, with a section and composite
contiguous to the identity. In the second subcomplex the only
restrictions are the incompatible pairs consisting of a base test
and its extra test, since one index in $P$ can adjust parity.
Thus the second subcomplex adds exactly $2^{s-h}$ simplices of
dimension $r-1$, each with its entire boundary already present.
After merging duplicates each boundary maps isomorphically onto
the boundary sphere. The boundary map from the relative group
$\Z^{2^{s-h}}$ to $\Z$ has all entries $\pm1$ and is onto.
Its kernel is free abelian of rank $2^{s-h}-1$, giving the
homology in degree $r-1$.

\subsection{Marked squares}
Retain the labels involving $x_1,x_2,y(x)$ as the core and
let $F$ be the simplex on the other $r-2$ base indices.
Let $K_b$ be the activity nerve on the core labels from assignments
with $x_1+x_2=b$ and put $K=K_0\cup K_1$.
Writing $\epsilon=1-r\bmod 2$, we have
\[
       D=(K_\epsilon*F)\cup(K*\partial F),\qquad
       \widetilde H_{r-1}(D)\cong H_2(K,K_\epsilon).
\]
If all $r-2$ remaining coordinates are prescribed to be one,
then $x_1+x_2=1-(r-2)=\epsilon$ in $\F_2$. If any is free,
it can absorb either parity. This proves the union formula.
The subcomplex $K_\epsilon*F$ is contractible. Relative to
it, the chains of the union are the chains of
$(K*\partial F,K_\epsilon*\partial F)$. In augmented chains,
joining with $\partial F$ tensors with the reduced chains of
an $(r-4)$-sphere and shifts degree up by one. Thus for each
positive degree $j$,
\[
  \HH_j(D)\cong H_{j-(r-3)}(K,K_\epsilon),
\]
where negative relative groups are zero. For $r=3$ the boundary
of the one-vertex simplex consists of the empty face alone,
so the relative pair is just $(K,K_\epsilon)$.

Here is the entire small enumeration. Each tuple counts faces of
$K\setminus K_\epsilon$ of sizes $1,2,3,4$ respectively.
After at least one edge is marked, at most four core labels
remain. The rows are exhaustive up to the symmetries of the square,
which preserve the parity $x_1+x_2$.
\begin{center}
\renewcommand{\arraystretch}{1.36}
\begin{tabular}{@{}clcc@{}}
\toprule
& Marked edges (thick) & Odd $r$ & Even $r$\\
\midrule
\markedsq{\sqtop} & One & $(0,0,1,0)$ & $(0,0,3,0)$\\
\markedsq{\sqtop\sqleft} & Two adjacent & $(0,0,0,0)$ & $(0,0,1,0)$\\
\markedsq{\sqtop\sqbot} & Two opposite & $(0,0,0,0)$ & $(0,0,1,0)$\\
\markedsq{\sqtop\sqleft\sqbot} & Three & $(0,0,0,0)$ & $(0,0,0,0)$\\
\markedsq{\sqtop\sqleft\sqbot\sqright} & Four & $(0,0,0,0)$ & $(0,0,0,1)$\\
\bottomrule
\end{tabular}
\end{center}
For explicit verification, label the corners $0,1,2,3$ in
row order from the top left, corresponding to $0,e_1,e_2,e_1+e_2$. For the four rows
$(x_1,x_2)=(0,0),(1,1),(1,0),(0,1)$ take the bit strings
$0000,0110,0101,0011$ and their bitwise complements.
For each string form the set of active labels by retaining the ones
at corners incident to no marked edge, including each marked edge
with at least one endpoint one, and including $i$ if $x_i=1$
and no marked edge is parallel to $e_i$. Take all subsets of
each such set. For odd $r$ count distinct subsets from the last
two rows absent in the first two, reversing the rows for even $r$.
The five edge sets can be taken as successive initial segments
of $(01,02,23,13)$ with the opposite pair $01,23$ inserted as
a separate case. This gives the table. In each column entry
the nonzero relative chain groups occupy at most one degree, so the answer
in degree two is free of rank equal to the third count.
These ranks and those for marked stars are already in the lists.

\subsection{From homology to homotopy}\label{sec:wedge}
In the unmarked case Section~\ref{sec:ranktable}
already gives the claimed homotopy type. For both kinds of marking, whenever
the rank in degree $r-1$ is positive, the calculations also
give vanishing in all higher degrees. In the star case
this follows from the dimensions of the attached simplices. In the square case the relative chains of $(K,K_\epsilon)$
then occur only in degree two. Since $d=r$ in all positive-rank cases,
Theorem~\ref{thm:dim} gives $(r-2)$-connectivity. Represent a
homology basis by spheres via Hurewicz. The resulting map from
their wedge is a homology equivalence of simply connected CW
complexes, hence a homotopy equivalence by Whitehead's theorem.

\begin{proof}[Conclusion of the proof of Theorem C]
All ranks in \eqref{eq:list} occur in the unmarked cases.
The forms $e_i$ and $y+v$ are distinct, nonzero and span $T^*$.
Proposition~\ref{prop:sign} realizes each choice simultaneously
by the two centralizer families, with the same $r$. The
upper bound follows by pulling back along Lemma~\ref{lem:param}
and, when $\HH_{r-1}\ne0$, using Proposition~\ref{prop:reduce}
to reach exactly the binary case just analyzed. This proves
attainment and completes the classification.
\end{proof}

\begin{example}[Zero rank and a higher sphere]\label{ex:zero}
Let $r\ge4$ be even and mark all four edges of the square.
In parity zero the corner string $1111$ activates every edge.
In parity one each string has one adjacent zero pair, and all
four such pairs occur. Hence $K$ is a tetrahedron with
$K_1=\partial K$. Since $\epsilon=1$, the union formula gives
$D=\partial(K*F)$, the boundary of an $(r+1)$-simplex.
Thus $D\simeq S^r$ although $\HH_{r-2}(D)=\HH_{r-1}(D)=0$.
To realize it take the additive group $T$, $B=\ker\lambda$
and $Z_i$ the common kernel of $W_i$. Minimal supplements
correspond to the vectors with $\lambda(x)=1$.
\end{example}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\end{document}